\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.04in,right=1.04in,top=1.02in,bottom=1.02in,
            headheight=23pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,tikz,fancyhdr,titlesec,caption}
\usepackage[hidelinks,pdfauthor={Jouni Helminen},
  pdftitle={Isometry-Gauge Quantization on Homogeneous Spaces}]{hyperref}
\definecolor{ink}{HTML}{172F44}
\definecolor{teal}{HTML}{00736F}
\definecolor{rust}{HTML}{AD4D25}
\definecolor{muted}{HTML}{485E70}
\definecolor{line}{HTML}{C9D6DB}
\renewcommand{\headrule}{\hbox to\headwidth{\color{line}\leaders\hrule height .55pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\color{teal}\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt}{7pt}
\titleformat{\subsection}{\large\sffamily\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{10pt}{4pt}
\newcommand{\topic}[2]{\newpage\markright{#1}\section{#2}}
\newcommand{\lead}[1]{\textbf{\color{ink}#1}\enspace}

\newcommand{\HH}{\mathbb H}
\newcommand{\SPD}{\mathrm{SPD}}
\newcommand{\RN}{\operatorname{RN}}
\newcommand{\asinh}{\operatorname{asinh}}
\newcommand{\gain}{\mathcal G}
\newcommand{\us}{\,\mu\mathrm{s}}
\newcommand{\ms}{\,\mathrm{ms}}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newtheoremstyle{result}{6pt}{3pt}{\normalfont}{}{\bfseries\color{teal}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{prop}{Proposition}
\newtheorem{thm}[prop]{Theorem}
\begin{document}
\thispagestyle{first}
{\centering
{\fontsize{23}{26}\selectfont\sffamily\bfseries\color{ink}Isometry-Gauge Quantization\par}
{\fontsize{17}{21}\selectfont\sffamily\color{ink}on Homogeneous Spaces \(M=G/K\)\par}
\smallskip{\small\sffamily\color{muted}Jouni Helminen, Independent Researcher, Finland\par}}
\medskip
\lead{Abstract.}An isometry preserves distances but can change which distances survive rounding.
We study a representation that stores a shared frame for a neighborhood and quantizes each point relative to it. For a specified scalar codec, the distortion ratio factors into a change of range and a change in the amplification of coordinate noise. This explains why a hyperbolic index can discard a long common path and why a spherical code gains little on diffuse data. In cross-model retrieval, a four-bit map recovers 130 of 200 matches in local frames, versus one in global coordinates. Congruence applies the same principle to positive-definite optimizer factors. A small generalized eigenvalue survives every change of basis. We show how to isolate this remaining precision requirement with a Schur complement whose error bound is quadratic in a verified residual.

\section{Which differences survive rounding?}
At hyperbolic depth 12, two nearby points can have a Lorentz product close to one even though its two terms are about \(6.6\times10^9\). Adjacent binary32 numbers there differ by 512. A more accurate subtraction cannot recover the low bits of terms already rounded. Yet a common Lorentz boost brings both points close to the origin without changing their product.

The order of operations matters. Choose a center \(c=g o\), apply \(g^{-1}\) while the data still resolve the differences of interest, then quantize. The cost of the frame can be shared across many points. We call this choice of coordinates an \emph{isometry gauge}. The resulting benefit depends on the observable, the local spread and the quantizer.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1pt,y=1pt,every node/.style={inner sep=0pt,font=\sffamily\fontsize{8.3}{10}\selectfont,text=ink}]
\draw[line] (150,1)--(150,119) (307,1)--(307,119);
\newcommand{\panel}[3]{\node[anchor=west,font=\sffamily\bfseries\small] at (#1,113)
  {\textcolor{teal}{#2}\enspace #3};}
\panel{0}{a}{Recall at ten}
\panel{160}{b}{Two-bit MSE gain}
\panel{317}{c}{Passage matches}
\newcommand{\pairrow}[5]{%
  \node[anchor=west] at (0,#1) {#2};
  \draw[line,line width=.6pt] (53,#1)--(137,#1);
  \draw[muted,line width=1pt] ({53+.84*#3},#1)--({53+.84*#4},#1);
  \fill[rust] ({53+.84*#3-2.6},#1-2.6) rectangle ++(5.2,5.2);
  \fill[teal] ({53+.84*#4},#1) circle (3);
  \node[anchor=west,text=muted] at (53,#1-9) {#5};}
\pairrow{87}{FP32, 12}{5.2}{99.6}{5.2 to 99.6\%}
\pairrow{58}{FP64, 40}{0}{100}{0 to 100\%}
\pairrow{29}{BF16 cap}{.33}{99.67}{0.33 to 99.67\%}
\fill[rust] (1,1) rectangle ++(5,5);
\node[anchor=west] at (10,3.5) {Global};
\fill[teal] (56,3.5) circle (3);
\node[anchor=west] at (63,3.5) {Local};
\begin{scope}[shift={(160,0)}]
\foreach \y/\lab/\pred/\obs in {87/DINOv3/1.156/1.15,58/Harrier/1.966/2.17,29/Mistral/1.946/4.01}{
  \node[anchor=west] at (0,\y) {\lab};
  \draw[line] (39,\y)--(113,\y);
  \draw[teal,line width=3.8pt] (39,\y)--({39+18*\obs},\y);
  \draw[ink,line width=1.2pt] ({39+18*\pred},\y-5)--++(0,10);
  \node[anchor=east] at (137,\y) {\obs\(\times\)};}
\draw[ink,line width=1.2pt] (3,0)--(3,8);
\node[anchor=west] at (10,4) {Mean-cosine estimate};
\end{scope}
\begin{scope}[shift={(317,0)}]
\foreach \y/\lab/\n/\col in {87/Global 4-bit/1/rust,58/Local 4-bit/130/teal,29/Local FP32/130/muted}{
  \node[anchor=west] at (0,\y+5) {\lab};
  \node[anchor=east,font=\sffamily\bfseries\footnotesize] at (135,\y+5) {\n};
  \fill[line!55] (0,\y-7) rectangle ++(135,5);
  \fill[\col] (0,\y-7) rectangle ++({.675*\n},5);}
\node[anchor=west] at (0,4) {Top one out of 200 passages};
\end{scope}
\end{tikzpicture}
\captionof{figure}{\textbf{What a local frame buys.} (a) Synthetic retrieval at two hyperbolic depths and in a narrow spherical cone. (b) Measured global-to-local error ratios against a cap estimate. Mistral exceeds the estimate by a factor of two. (c) A single Householder frame per model preserves the full-precision local score when the bridge weights are packed into four bits.}
\end{minipage}
\end{center}

\lead{Relation to prior work.}Yu and De Sa~\cite{yu} use integer tilings to control numerical error in hyperbolic embeddings. Here the shared object is a local frame. We specify it by a path of relative boosts, a single pole or a matrix factor. This lets us compare the three geometries using the same distortion calculation and identify what a frame cannot repair.

Table~\ref{tab:results} separates the effects of representation, search and arithmetic. In particular, we measure the cost of updating optimizer factors separately from the cost of training.

\topic{Error and distortion}{What the frame changes}
Let \(G\) act transitively by isometries on \(M\), let \(o\) be a reference point and let \(K\) be its stabilizer. Then \(M=G/K\). A neighborhood centered at \(c_i=g_i o\) stores one lift \(g_i\) and local coordinates \(z_i=g_i^{-1}x\). Replacing \(g_i\) by \(g_i k\), with \(k\in K\), changes \(z_i\) to \(k^{-1}z_i\). In either frame,
\[
 d(x,y)=d(g_i^{-1}x,g_i^{-1}y),\qquad
 z_j=(g_j^{-1}g_i)z_i .
\]
Exact chart changes telescope around every loop. For independently supplied frame transports \(U_{ji}\in K\), let \(F_i\) be transport from a root along a spanning tree. Path independence holds exactly when \(F_j^{-1}U_{ji}F_i=I\) on every non-tree edge, since then every edge equals \(F_jF_i^{-1}\).

A scalar quantizer generally fails to commute with this transformation. It partitions coordinate space into cells whose size and orientation depend on the chosen axes and ranges.

\subsection*{Two ways to lose a difference}
Write \(u=2^{-p}\) for binary precision \(p\) including the leading bit. We assume round-to-nearest with even ties, normal-range arithmetic and exact zeros. For a nonzero sum \(s=\sum_j a_j\), the sharp relative error under separate perturbations of its terms is
\begin{equation}
 \max_{|\delta_j|\le\eta}\frac{\left|\sum_j\delta_j a_j\right|}{|s|}
 =\eta\,\frac{\sum_j|a_j|}{|s|}=\eta\,\mathcal C.
 \label{eq:box}
\end{equation}
The triangle inequality gives the bound and \(\delta_j=\eta\,\mathrm{sgn}(a_j)\) attains it. A sequential dot product of length \(n\) on stored operands has the usual bound with \(\eta=\gamma_n=nu/(1-nu)\) for \(nu<1\)~\cite{higham}. A particular evaluation can be exact.

Two numbers round to the same float \(b\) exactly when both lie between the midpoints to its neighbors \(b^-,b^+\), with ties assigned to the even significand. No subsequent arithmetic on that code can separate them.

\subsection*{A common distortion measure}
Let \(z=J_g x+t_g\) be the local coordinates we wish to recover from ambient data. Compare coding \(x\) first and applying this affine readout with coding \(z\) directly. Both errors are measured in the same \(m\)-dimensional space, before any nonlinear reconstruction.

\begin{prop}[Range and amplification]\label{prop:gain}
Use \(b\) bits per component, independent subtractive dithers and valid scalar ranges \([-A_g,A_g]\) and \([-A_\ell,A_\ell]\). The ratio of mean squared Euclidean errors is
\begin{equation}
 \gain=\frac{D_g}{D_\ell}
 =\left(\frac{A_g}{A_\ell}\right)^2\frac{\norm{J_g}_F^2}{m}.
 \label{eq:gain}
\end{equation}
\end{prop}
\begin{proof}
For range \(A\), set \(\Delta=2A/(2^b-1)\). Add a uniform dither on \([-\Delta/2,\Delta/2)\), round to the nearest grid point starting at \(-A\), and subtract the shared dither. Even at the endpoints, the nearest grid index lies in range almost surely. Translation modulo \(\Delta\) makes the error uniform in a centered cell. Thus its covariance across components is \(\Delta^2 I/12\). Taking the trace after applying \(J_g\), or \(I_m\) for direct coding, gives~\eqref{eq:gain}.
\end{proof}

\lead{Accounting.}An \(m\)-component code with \(s\) bits of amortized side information costs \(mb+s\) bits. With unrestricted codecs and the same side information, composing the encoder and decoder with inverse isometries preserves optimal intrinsic distortion. Equation~\eqref{eq:gain} applies to the specified scalar code.

\topic{Hyperbolic retrieval}{Cancel the shared path before computing distance}
On the hyperboloid \(\HH^d=\mathrm{SO}^+(d,1)/\mathrm{SO}(d)\) of curvature \(-1\), write \(x=(\cosh\rho,\sinh\rho\,v)\) with \(\norm v=1\). The Lorentz product \([x,y]=x_0 y_0-x_s\trans y_s\) equals \(\cosh d(x,y)\). For radii \(\rho,\sigma\), Cauchy--Schwarz bounds \(\mathcal C\) in~\eqref{eq:box} by \(\cosh(\rho+\sigma)/[x,y]\). A self-pair attains \(\cosh(2\rho)\). The uncertainty interval then reaches zero at \(u\cosh(2\rho)=1\).

\begin{prop}[An exact storage collision]
On a coordinate axis at \(\rho=m\log 2\), \(m\) a positive integer, the time and axial coordinates round to the same number exactly when \(2m\ge p+1\), assuming the neighboring binades are normal and in range.
\end{prop}
\begin{proof}
The coordinates are \(2^{m-1}\pm2^{-m-1}\). At the central power of two the lower half-gap is \(2^{m-p-2}\) and the upper one is twice as large. The central significand is even. Comparing the offset to the smaller half-gap gives the claim.
\end{proof}
For binary64 this happens at \(m=27\). The stored vector is null. Two successive depths in this family have stored product zero, yet in the nearer point's frame the pair is \((1,0),(5/4,3/4)\). Even binary32 represents both exactly. The two points lose their separation well before overflow.

\subsection*{From one chart to an atlas}
Within a chart of radius \(R\), compute \(2([x,y]-1)=\norm{x_s-y_s}^2-(x_0-y_0)^2\). The height function \(w\mapsto\sqrt{1+\norm w^2}\) has gradient norm at most \(\tanh R\), so the two-term condition number is at most \(\cosh(2R)\). At center depth \(\rho\), the spatial rows of the inverse boost have squared Frobenius norm \(d-1+\cosh(2\rho)\). Using ranges \(\cosh(\rho+R)\) and \(\sinh R\) in~\eqref{eq:gain} gives
\[
 \gain_{\HH}=\frac{d-1+\cosh(2\rho)}{d}\,
             \frac{\cosh^2(\rho+R)}{\sinh^2 R}.
\]
To avoid storing deep global centers, represent each child by a boost relative to its parent. Delete the common root prefix of two addresses. Let \(T_1,\ldots,T_h\) be the remaining transitions, \(P=T_h\cdots T_1\), and \(\epsilon_i=d(\widehat x_i,T_i\widehat x_{i-1})\) for decoded iterates. Isometry and repeated triangle inequalities give
\begin{equation}
 d(P^{-1}\widehat x_h,x_0)=d(\widehat x_h,Px_0)
 \le d(\widehat x_0,x_0)+\sum_{i=1}^h\epsilon_i .
 \label{eq:path}
\end{equation}
For boosts of length \(\delta_i\) with \(\cosh\delta_i\le B\), radii at most \(R\) and \((d+2)u<1\), we have
\[
 \epsilon_i\le \big[(1+\gamma_{d+2})^2-1\big]\sqrt{d-2+2B^2}\sqrt{\cosh(2R)} .
\]
Indeed, reconstruct height by a sequential sum and square root, then apply once-rounded spatial rows by sequential dots. Height and matrix evaluation each contribute at most \(\gamma_{d+2}\) per term. Multiply the spatial-row Frobenius norm by the input Euclidean norm. Lifting spatial errors back to the shell cannot enlarge them since its metric is \(I-ww\trans/(1+\norm w^2)\preceq I\).

Thus~\eqref{eq:path} grows at most linearly in the remaining hops, independently of the shared depth.

\lead{Why the radius matters.}Go out to radius \(R\), insert a perpendicular boost of rapidity \(a\), then retrace. Pairing the two points at the turn gives endpoint error \(2\asinh(\cosh R\,|\sinh(a/2)|)\). Its derivative in \(|a|\) at zero is \(\cosh R\). Short edges alone cannot guarantee a uniform linear error bound.

\topic{Spherical features}{Separate the pole from the signal}
On \(S^{d-1}=\mathrm{O}(d)/\mathrm{O}(d-1)\), the difficulty is the stationary maximum of cosine. Let \(\alpha\) be the angle between two points and let \(\theta\) be a cap radius. The chord \(D=2\sin(\alpha/2)\) is first order in \(\alpha\), while \(1-\cos\alpha=D^2/2\) is second order. Since the predecessor of one is \(1-u\) and one wins the midpoint tie,
\begin{equation}
 \RN(\cos\alpha)=1
 \quad\Longleftrightarrow\quad
 \alpha\le 2\arcsin(\sqrt{u}/2).
 \label{eq:tie}
\end{equation}
For bfloat16 (BF16), \(p=8\) and the threshold is \(0.06251\) radians. This is an exact test for one rounding of the true cosine. Rounding the vectors first can move the dot product in either direction. In Figure~1a, 4,096 points on \(S^{127}\) have half-normal angular offsets with scale 0.05 radians. We compare BF16-rounded dots with squared distances between BF16 transverse vectors, with FP32 accumulation and FP64 ground truth.

\subsection*{A stable reflection and its distortion}
For a unit center \(c\), choose \(s=-1\) if \(c_1\ge0\) and \(s=1\) otherwise. With \(v=c-se_1\), set
\[
 Q=s\left(I-\frac{2vv\trans}{v\trans v}\right),\qquad
 v\trans v=2(1+|c_1|),\qquad Qc=e_1 .
\]
The denominator is at least two and the projector identity gives \(Q\trans Q=I\). In a cap of radius \(\theta<\pi/2\), write \(Qx=Y(w)=(\sqrt{1-\norm w^2},w)\), where \(\norm w\le\sin\theta\). Projection and the derivative of \(Y\) give
\[
 \norm{w-z}\le \norm{Y(w)-Y(z)}\le \sec\theta\,\norm{w-z}.
\]
If storage rounds each transverse component with relative error at most \(u\), put \(b_0=(1+u)\sin\theta<1\). The same derivative bound on this larger ball gives, for exact decoding,
\[
 \frac{|\widehat D-D|}{D}
 \le\frac{u(\norm w+\norm z)}{D\sqrt{1-b_0^2}}.
\]
Thus pairs separated on the scale of the cap retain \(O(u)\) relative accuracy away from the equator. Arbitrarily close pairs can still share a rounding cell.

The transverse rows of \(Q\) are orthonormal. For scalar ranges one and \(\sin\theta\), equation~\eqref{eq:gain} therefore reduces to \(\gain_S=\csc^2\theta\). The gain comes entirely from the smaller range. A global residual code that already adapts its scale can largely remove this advantage.

\subsection*{From a cap model to a cross-model map}
Figure~1b compares measured two-bit mean squared error (MSE) ratios with \(1/(1-\bar c^2)\), using mean center cosine \(\bar c\) as a proxy for \(\cos\theta\). DINOv3 ViT-L/16, Harrier and Mistral have \(\bar c=0.367,0.701,0.697\), respectively. The two text encoders have almost identical means but different gains. A mean does not specify a cap boundary or the tails seen by a four-level quantizer.

For transfer, we estimate one pole per model from 600 paired Mistral-Multimodal-Embed and LateOn representations. Ridge regression \(U_s W\approx U_t\) maps 1,023 source coordinates to 767 target coordinates. We tune the penalty on a fifth of the training set and refit. We cap squared norms at 0.98 before lifting predictions back to the target sphere. On 200 unseen passages, four-bit and FP32 local maps each retrieve 130 correct matches. Global ridge gets 131 in full precision and one at four bits. The poles store the mean directions separately.

\topic{Positive-definite factors}{Quantize a positive-definite factor near the identity}
The cone \(\SPD(d)=\mathrm{GL}(d)/\mathrm{O}(d)\) carries the affine-invariant distance~\cite{bhatia}
\[
 d(A,C)=\norm{\log(C^{-1/2}AC^{-1/2})}_F .
\]
Its square sums the squared logarithms of the generalized eigenvalues of \((A,C)\). Congruence by any invertible matrix preserves these roots. In particular, \(A\mapsto C^{-1/2}AC^{-1/2}\) moves the anchor \(C\) to \(I\) while preserving all pairwise distances.

\begin{prop}[A sharp local condition bound]
If \(d(A,C)\le R\), the local matrix \(L=C^{-1/2}AC^{-1/2}\) satisfies \(\kappa_2(L)\le e^{\sqrt 2 R}\). Equality is attainable in every dimension \(d\ge2\).
\end{prop}
\begin{proof}
Let \(\ell\) collect the log eigenvalues of \(L\). Then \(\log\kappa_2(L)=\ell_{\max}-\ell_{\min}\le\sqrt2\norm\ell_2\) by Cauchy--Schwarz. Two nonzero entries \(R/\sqrt2,-R/\sqrt2\) attain the bound for \(R>0\).
\end{proof}

In contrast, symmetric perturbations of size \(\norm E_2\le\eta\norm A_2\) can change the smallest eigenvalue by a fraction \(\eta\kappa_2(A)\). The Rayleigh quotient gives the bound and a negative rank-one perturbation along a bottom eigenvector attains it. A singular matrix enters this ball when \(\eta\kappa_2(A)\ge1\). Once stored as singular, a matrix stays singular under any invertible congruence.

For the affine residual \(L-I\), use Frobenius-orthonormal symmetric coordinates, scaling the off-diagonals by \(\sqrt2\). In an eigenbasis of \(C\) the readout scales coordinate \(ij\) by \(1/\sqrt{\lambda_i(C)\lambda_j(C)}\). With \(m=d(d+1)/2\), equation~\eqref{eq:gain} becomes
\[
 \gain_{\SPD}=\frac{A_g^2}{m A_\ell^2}
 \sum_{i\le j}\frac{1}{\lambda_i(C)\lambda_j(C)}.
\]
A log code instead stores \(T=\log L\) and reconstructs \(C^{1/2}\exp(T)C^{1/2}\). This guarantees positivity in exact arithmetic. For noncommuting matrices, Euclidean distances between logs can differ from \(d\), and the affine distortion formula no longer applies directly.

\subsection*{Four-bit Shampoo without a spectral decomposition}
Shampoo preconditions a matrix gradient from both sides using inverse roots of accumulated Gram matrices~\cite{shampoo}. We store a log displacement per \(32\times32\) factor, refreshing the anchor every third observation or sooner for large displacements. The two-stage implementation (MP-2S) uses coupled Newton--Schulz iterations on a scaled, ridged factor and its square root to obtain the inverse fourth root. This replaces the spectral decomposition with batched products, using 19 iterations on the factor and 11 on its square root.

The packed upper triangle costs \(528/2=264\) bytes plus four bytes for its scale. Each block also needs a 2,112-byte anchor and a 4,096-byte root cache. This distinction matters in text training, where factor storage falls from 8.16 to 6.45 MB despite the much smaller displacement.

On matched vision gradients the mean cosine of the two-sided action against FP32 rises from 0.99388 for four-bit eigendecomposition to 0.99962 for MP-2S. On text it falls from 0.99764 to 0.98711. These are measurements before momentum and polar normalization. To isolate the learned metric, we freeze the two inverse roots at identity and retain momentum, polar normalization and unit root-mean-square scaling.

At equal token counts, the learned metric lowers byte perplexity by about 1\% relative to this control. The much larger gap to AdamW therefore cannot be attributed to the metric alone. In particular, the \(26.15\times\) improvement in Table~\ref{tab:results} applies only to the vision factor update.

\topic{Mixed-precision certification}{Where a change of frame stops helping}
Let a symmetric form \(W\) act on a finite space with Gram matrix \(M_0\succ0\). Its smallest generalized eigenvalue is
\[
 \lambda_*=\min_{x\ne0}\frac{x\trans W x}{x\trans M_0 x}.
\]
Congruence of both matrices by an invertible \(P\) leaves this quotient's range unchanged by substitution \(x=P\trans y\). For example, take \(W=\operatorname{diag}(1,\varepsilon)\) and \(M_0=I\), with \(0<\varepsilon<1\). Making \(W\) the identity changes the Gram matrix to \(\operatorname{diag}(1,\varepsilon^{-1})\). The margin remains \(\varepsilon\).

In orthonormal coordinates the distance of a positive form to singularity in spectral norm is \(\lambda_*\), by the rank-one perturbation of Section~5. When this margin is small, we can still change \emph{where} precision is spent. The following test accepts a cheap solve only after checking its error against the remaining margin.

\begin{thm}[Quadratic residual bound]\label{thm:schur}
Partition \(W\) with \(A\succeq aI\), \(a>0\), and define
\[
 W=\begin{pmatrix}A&B\\B\trans&D\end{pmatrix},\qquad
 S=D-B\trans A^{-1}B,\qquad R=B-AY .
\]
For every candidate \(Y\), let \(H_Y=D-B\trans Y-Y\trans B+Y\trans AY\). Then
\begin{equation}
 H_Y-\frac{\norm R_2^2}{a}I\preceq S\preceq H_Y .
 \label{eq:schur}
\end{equation}
In particular, if \(\norm{\widehat H-H_Y}_2\le e\) and \(\norm R_2\le r\), a certified lower bound on \(\lambda_{\min}(\widehat H)\) strictly above \(e+r^2/a\) proves \(W\succ0\).
\end{thm}
\begin{proof}
Put \(X=A^{-1}B\). Completing the square gives
\[
 \begin{pmatrix}x\\y\end{pmatrix}^{\!\mathsf T} W\begin{pmatrix}x\\y\end{pmatrix}
 =(x+Xy)\trans A(x+Xy)+y\trans Sy .
\]
Minimizing over \(x\) gives \(y\trans Sy\). Setting \(x=-Yy\) instead gives \(y\trans H_Y y\). Their difference is \(y\trans R\trans A^{-1}Ry\), between zero and \(\norm R_2^2\norm y^2/a\). The lower bound is sharp for \(A=aI\) along a top right singular vector of \(R\). The strict test follows by the Rayleigh quotient.
\end{proof}

\lead{Why verify the residual?}The shortcut \(D-B\trans Y\) retains a first-order solve error. Even a positive \(H_Y\) alone can mislead. For \(A=B=1\), \(D=1/2\), \(Y=0\), we have \(H_Y=1/2\) but \(S=-1/2\). Subtracting the penalty in~\eqref{eq:schur} recovers the exact negative value.

\subsection*{A two-dimensional core for a spline form}
We tested seven finite Bombieri--Weil forms on translates of quintic cardinal splines. Put the two endpoint splines last. The interior block \(A\) is symmetric Toeplitz, and \(B=[b,Jb]\) with \(J\) reversal. Since \(AJ=JA\), a single approximate solve gives \(Y=[y,Jy]\). We enclose the row and residual using Arb ball arithmetic~\cite{arb}. A verified triangular congruence \(C\trans AC\succeq mI\), \(\norm C_2^2\le U\), supplies \(a=m/U>0\).

Writing \(H=H_Y\), the two diagonals coincide. We test for a positive lower endpoint of \(H_{11}-|H_{12}|-2\norm{b-Ay}^2/a\). All seven spaces pass. At width 8.00 the first attempt was inconclusive, then 192-bit outer arithmetic and a 256-bit row and core sufficed. The proof covers only these finite spans.

\topic{Evidence and scope}{Measurements and scope of verification}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Local representations and their controls.} Recall at \(k\) (R@\(k\)) is the fraction of reference neighbors recovered. CPU timings use one Apple M1 Max core. GPU timings use an RTX 3090.}
\label{tab:results}
\centering
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrl@{}}
\toprule
\textbf{Workload} & \textbf{Measure} & \textbf{Control} & \textbf{Local or mixed method}\\
\midrule
\(\HH^{16}\), depth 12 & R@10, 100k & 5.2\% FP32 & 99.6\%, 2-bit + FP16\\
\(\HH^{16}\), depth 40 & R@10, 512 & 0\% FP64 & 100\%, FP32 atlas storage\\
\(\SPD(8)\), \(\kappa=10^8\) & R@10 & 39.0\% FP32 & 97.25\%, 2-bit + FP16\\
DINOv3, 100k & R@10 & 47.8\% BF16 & 55.88\%, 94.0\% reranked\\
NEON, packed & Batch / single & \multicolumn{2}{l}{\(24.6/33.0\us\) per query, \(45.3/54.8\us\) with reranking}\\
Mistral to LateOn & 4-bit R@1 & 1/200 & 130/200, 406,705 bytes\\
\midrule
MP-2S, vision & Factor update & \(12.624\ms\) & \(0.483\ms\) (\(26.15\times\))\\
MP-2S, text & Factor update & \(20.089\ms\) & \(3.223\ms\) (\(6.23\times\))\\
WikiText-2 & Byte perplexity & 7.37 AdamW & 4.76 with polar, 4.81 identity + polar\\
\midrule
Weil, width 8.00 & 192 splines & \multicolumn{2}{l}{\(41.4\ms\) including retry, 465 prime powers}\\
Seven spline spaces & Two-vector Schur & \multicolumn{2}{l}{\(5.7\)--\(13.4\times\) kernel, \(1.54\)--\(2.16\times\) complete}\\
Lean 4.37.1 & Fresh replay & \multicolumn{2}{l}{67 theorems (55 algebraic identities and 12 Schur results)}\\
\bottomrule
\end{tabular*}
\end{minipage}

\smallskip
\lead{Retrieval.}At depth 12 we rerank 48 candidates against a 250-point cluster reference. At depth 40 the reference shares the atlas transport and its FP64 intermediates. SPD recall compares two log-based scores with affine-invariant neighbors in known clusters, combining metric and rounding errors.

\lead{Search and transfer.}We simulate 500 points per DINOv3 centroid on 200 CIFAR-100 images using a 64-frame trajectory for scale. Each query scans one episode and optionally reranks 48 FP32 rows. Warm times cover native batches of 80 or single Python calls. Transfer uses 400 MATH-500 problems and 400 WikiText-2 passages. The 406.7\,kB includes both poles and the header.

\lead{Training.}Factor times compare synchronized warm updates with four-bit eigendecomposition on identical gradients, including packing and cache writes. Byte perplexity averages three seeds at 2.048 million targets each on a five-layer, 9M-parameter Transformer. AdamW processes 401k bytes/s versus 271k for MP-2S with polar. On CIFAR-100, identity plus polar slightly leads the learned metric, 19.44\% to 19.39\%.

\lead{Certification.}Kernel ratios use identical prebuilt rows. Complete calls include row construction at each method's first successful precision on a 64-bit grid, excluding the search. The verifier reruns CPU examples, spline certificates and both Lean modules. Lean checks algebraic implications. Floating-point code, timings and the spline row formula lie outside the formal proof.

\lead{Conclusion.}Choose the frame before rounding, measure the error in a common readout, and reserve higher precision for the part of the observable that no isometry can change.

\begingroup
\small
\titlespacing*{\section}{0pt}{6pt}{2pt}

\endgroup
\end{document}